\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\cH}{\mathcal{H}}

\usepackage{tikz}
\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother

\theoremstyle{plain}\sharedtheorem{fact}{Fact}\crefname{fact}{Fact}{Facts}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cS}{\mathcal{S}}
\title[Elliptic domains are complete K\"ahler]{Elliptic domains in Stein manifolds are complete K\"ahler}
\author{Ryosuke Adachi}
\email{ryosuke.adc38@gmail.com}
\urladdr{https://orcid.org/0009-0004-2953-4345}
\date{December 27, 2026}
\begin{document}
\begin{abstract}
We show that every elliptic domain in a Stein manifold admits a complete K\"ahler metric, which answers a question of Kusakabe.
More precisely, such a domain is the complement of an analytic subset of codimension at least two in a Stein manifold.
We also show that if the complement of a compact set $K$ in a Stein manifold of dimension at least two is subelliptic, then $K$ is finite.
\end{abstract}
\maketitle
{\setcounter{tocdepth}{1}\hypersetup{linkcolor=black}\tableofcontents}
\section{Introduction}\label{sec:introduction}

A complex manifold is called \emph{elliptic} if it has a dominating spray, that is, if its points can be moved holomorphically in all directions by one family of entire maps (\cref{def:spray}).
Gromov \cite{Gr89} introduced this notion and proved that maps from Stein manifolds to elliptic manifolds satisfy the Oka principle.
Conversely, a Stein manifold is elliptic if maps from Stein manifolds to it satisfy the Oka principle \cite[Proposition~5.6.15]{Fo17}, but an elliptic manifold need not be Stein.
The simplest example is $\C^2\setminus\{0\}$.

This raises the question how far an elliptic domain in a Stein manifold can be from being Stein.
Kusakabe \cite{Ku26} proved that such a domain is Stein if it is the interior of its closure, and he asked whether every elliptic domain in a Stein manifold admits a complete K\"ahler metric \cite[Problem~1.4]{Ku26}.
We answer this question in the affirmative.
In fact, the example $\C^2\setminus\{0\}$ is typical, because every elliptic domain in a Stein manifold is the complement of an analytic subset of codimension at least two in a Stein manifold.

\subsection{Results}\label{subsec:results}

\begin{definition}\label{def:spray}
A \emph{spray} on a complex manifold $X$ is a holomorphic map $s\colon E\to X$ on the total space of a holomorphic vector bundle $E\to X$ of finite rank such that $s(0_x)=x$ for all $x\in X$.
It \emph{dominates} at $x$ if the differential of $s_x=s|_{E_x}$ at $0_x$ maps onto $T_xX$.
Finitely many sprays on $X$ \emph{dominate jointly} at $x$ if the images of these differentials together span $T_xX$.
The manifold $X$ is \emph{elliptic} if one spray on $X$ dominates at every point, and \emph{subelliptic} if finitely many sprays on $X$ dominate jointly at every point.
\end{definition}

The Stein manifold in our first result is the envelope of holomorphy of the domain.
Even for a domain in $\C^n$, the envelope can have several sheets over $\C^n$, so we work with Riemann domains from the beginning.
A \emph{Riemann domain} over a complex manifold $Y$ is a connected complex manifold $X$ with a locally biholomorphic map $X\to Y$.
If $Y$ is Stein, then $X$ has an \emph{envelope of holomorphy}, a Stein Riemann domain $Z$ over $Y$ with a canonical map $j\colon X\to Z$ through which all holomorphic functions on $X$ extend \cite[Section~2]{JP13}.

\begin{theorem}\label{thm:envelope}
Let $X$ be an elliptic Riemann domain over a Stein manifold, for example an elliptic domain in a Stein manifold, and let $j\colon X\to Z$ be the canonical map to its envelope of holomorphy.
Then $j$ is an open embedding, and $Z\setminus j(X)$ is an analytic subset of $Z$ of codimension at least two.
In particular, $X$ admits a complete K\"ahler metric.
\end{theorem}

The metric exists by a theorem of Grauert \cite{Gra56} on complements of analytic sets in Stein manifolds.
For the proof it suffices that every point of $X$ has a spray on $X$ that dominates at this point, and even a discrete set of exceptional points is allowed (\cref{thm:exceptions}).
On the other hand, the second assertion of the theorem does not hold for subelliptic domains.
For every $n\ge3$, the domain $X_n\subset\C^n$ of \cite[(1.1) and Theorem~1.2]{AdR} is subelliptic and has the envelope $\C^n$, but its complement is not analytic.

Our second result shows that the complement of a compact set is rarely subelliptic.

\begin{theorem}\label{thm:compact}
Let $Y$ be a Stein manifold of dimension at least two, and let $K\subset Y$ be a compact set.
If $Y\setminus K$ is subelliptic, then $K$ is finite.
\end{theorem}

To our knowledge, both theorems are new already for domains in $\C^2$.
Apart from the convex case \cite[Theorem~1.3]{AdR}, earlier results on finite families of sprays on complements of compact sets are proved by extending the bundles of the sprays, which requires dimension at least three.
For this reason, Andrist and Wold \cite{AW13} left open whether the complement of a closed ball in $\C^2$ is elliptic or subelliptic.
Kusakabe \cite[Corollary~1.5(1)]{Ku26} proved that it is not elliptic, and it is not subelliptic either by \cite[Theorem~1.3]{AdR} or \cref{thm:compact}.
Our proof also extends the bundles in dimension at least three, but it uses a different argument in dimension two.
For $Y=\C^n$, the converse of \cref{thm:compact} holds, because the complement of a finite set in $\C^n$ is elliptic \cite[Proposition~6.4.1(a)]{Fo17}.

\subsection{Method of proof}\label{subsec:method}
The idea behind \cref{thm:envelope} is that a dominating spray keeps a certain distance from the boundary.
Let $X\subset\C^n$ be an elliptic domain that contains a Hartogs figure $\cH$ in the polydisc $\Delta^n$, and let $M=\Delta^n\setminus X$ be the set of missing points.
Let $s$ be a dominating spray on $X$. From a point $x\in X$, it reaches all points of a ball $B(x,r(x))$, so this ball is contained in $X$.
Hence a boundary point $q$ of $X$ cannot have a neighborhood in which $r(x)$ is bounded from below by a positive constant.
The radius $r(x)$ is controlled by the Taylor coefficients of $s_x$, and after a normalization these are meromorphic functions of $x$, which extend from $\cH$ to $\Delta^n$.
Away from their poles, $r(x)$ is bounded from below, so $M$ is contained in the polar hypersurface $D$, as in the work of Kusakabe \cite{Ku26}.

The main new step is to show that most points of $D$ are not missing either.
Suppose that $D$ is irreducible, and choose a spray $s$ that dominates at some point of $D\cap X$.
Let $t$ be a coordinate transverse to $D$.
Near the chosen point, the poles of the coefficients at $t=0$ can be canceled by a linear change $s_x(T(t)\xi)$ of the variable $\xi\in E_x$.
Whether such a matrix $T(t)$ exists is an algebraic condition on the Laurent coefficients in $t$, which are again meromorphic functions, now on $D$.
Since the condition holds near one point, it holds on $D$ outside a smaller analytic set $D'$, and there the radius is again bounded from below.
Hence $M\subset D'$, and $M$ has codimension at least two.
The same argument applies to every analytic set that contains a point of $X$, and it follows that $M$ itself is analytic.
If $X$ is a Riemann domain, the bounds are the same on all sheets, so $X$ is a covering outside a set of codimension two.
Since the complement of such a set in $\Delta^n$ is simply connected, there is only one sheet.

For \cref{thm:compact}, we have several sprays $s_1,\dots,s_k$ on $X=Y\setminus K$, and none of them needs to reach a ball.
However, at each point of a hypersurface, one of them is transverse to it, and this is enough to show that $K$ is contained in a countable union of analytic sets of codimension two.
Here the compactness of $K$ provides the Hartogs figures, which fit at points of $K$ where a strictly plurisubharmonic function is maximal, for example at the points farthest from the origin if $Y=\C^n$.
Since $K$ is so small, it is discrete if $\dim Y=2$, and in higher dimensions the bundles of the sprays extend across $K$ as sheaves by a theorem of Siu \cite{Siu71}, and the differentials of the sprays extend with them.
At a point of $K$ they cannot span the tangent space, because otherwise the sprays would reach this point from $X$.
Hence $K$ is exactly the set where they do not span, so it is analytic, and a compact analytic set in a Stein manifold is finite.

\subsection{Relation to earlier work}\label{subsec:earlier}
\emph{Elliptic domains.}
Kusakabe \cite[Theorem~1.2]{Ku26} proved that an elliptic domain becomes Stein near each boundary point after the removal of polar sets of meromorphic functions.
\Cref{thm:envelope} shows that one can instead add an analytic set of codimension at least two to obtain a Stein manifold, and this set is determined by the domain.

\emph{Complements of compact sets.}
For Stein manifolds of dimension at least three, Andrist, Shcherbina and Wold \cite[Theorem~1.1]{ASW16} proved that a compact set with elliptic complement has only finitely many accumulation points.
Their proof uses that the set is holomorphically convex \cite[footnote~2]{Ku20}, and Kusakabe \cite[Lemma~3.3]{Ku20} proved a corresponding statement for such sets and finite families of sprays.
For holomorphically convex sets in these dimensions, the finiteness in \cref{thm:compact} can also be deduced from the extension theorems in \cite{ASW16} and Siu's theorem \cite{Siu71} by an argument similar to that of \cref{subsec:end-compact}.
\Cref{thm:compact} also covers dimension two and compact sets that are not holomorphically convex.

\emph{The companion paper.}
The normalization of the Taylor coefficients is the selection lemma of \cite{AdR}, which we recall in \cref{fact:selection}.
For the complement of a closed ball in $\C^n$, $n\ge2$, the companion paper proves more than \cref{thm:compact}, namely that every spray $s\colon E\to X$ on it is the projection of the bundle $E$ \cite[Theorem~1.3]{AdR}.

\subsection{Outline}\label{subsec:outline}
\Cref{sec:figures} contains preparations on small closed sets, Hartogs figures and the selection lemma.
In \cref{sec:taylor}, we prove the estimates and construct maps along analytic sets that are given by the sprays.
\Cref{sec:lifted,sec:envelopes} contain the proof of \cref{thm:envelope}, and \cref{sec:families,sec:holes} the proof of \cref{thm:compact}.
\Cref{sec:questions} lists two questions.

\subsection{Notation}\label{subsec:notation}
Complex manifolds are Hausdorff and second countable.
An analytic subset of a complex manifold is closed, and the empty set has every codimension.
A hypersurface is an analytic subset of pure codimension one, possibly empty.
We write $W_{\mathrm{reg}}$ for the set of smooth points of an analytic set $W$.
We write $\Delta$ for the open unit disc in $\C$ and $\rho\Delta^n$ for the polydisc of radius $\rho$.
A bar denotes the topological closure.

\subsection*{AI disclosure}
The proofs of the main results were found with GPT-6.3 Astra.
The text, the comparison with the literature and the review of the manuscript were produced with GPT-6.3 Astra, Claude Fable~5.2 and Claude Opus~5.6.
The author directed the research and the revision of the manuscript, and chose the problem and the standards for publication.
The author is responsible for the submission.

\section{Hartogs figures and the selection lemma}\label{sec:figures}
This section collects what we need on small closed sets, on Hartogs figures and on the Taylor coefficients of sprays.

\subsection{Countably thin sets}\label{subsec:thin}
The sets that we remove from a manifold are at first contained only in countably many analytic sets, each defined in its own open set.

\begin{definition}\label{def:thin}
Let $Y$ be a complex manifold, let $K\subset Y$ be a closed subset, and let $c\ge1$.
We call $K$ \emph{countably thin of order $c$} in $Y$ if it is contained in a countable union of analytic sets of codimension at least $c$, each closed in some open subset of $Y$.
\end{definition}

For $c=1$, such sets are called thin in \cite{Siu71}.
Since $Y$ is second countable, the condition is local, and it can be checked near each point of $K$.
A countably thin set of order one has measure zero in every chart, so its complement is dense.
For order two, we use the following facts, which are trivial in dimension one.

\begin{fact}[{\cite[Lemma~3.4]{AdR}}]\label{fact:removal}
Let $K$ be countably thin of order two in a connected complex manifold $Y$.
\begin{enumerate}
\item\label{it:rem-baire} For every nonempty closed subset $K'$ of $K$ there is an open set $O\subset Y$ such that $O\cap K'$ is nonempty and contained in an analytic subset of $O$ of codimension at least two.
\item\label{it:rem-connected} The set $Y\setminus K$ is connected and dense in $Y$.
\item\label{it:rem-functions} Holomorphic functions on $Y\setminus K$ extend to holomorphic functions on $Y$. If $f_1,f_2,\dots$ are such functions and $m_1,m_2,\dots$ are positive integers such that every point of $Y\setminus K$ has a neighborhood on which $\lvert f_j\rvert\le\Lambda^{m_j}$ for all $j$, with a constant $\Lambda$, then the extensions have this property at every point of $Y$.
\item\label{it:rem-sets} The closure in $Y$ of a hypersurface of $Y\setminus K$ is a hypersurface of $Y$.
\end{enumerate}
\end{fact}

A countably thin set of order two contains no nonempty relatively open subset of a hypersurface of an open subset of $Y$, by \ref{it:rem-baire} applied to the closure of a smaller relatively compact open piece of the hypersurface.

\subsection{Hartogs figures}\label{subsec:figures}
We write the coordinates of $\Delta^n$, $n\ge2$, as $(z,w)$ with $z\in\Delta$ and $w=(w_1,\dots,w_{n-1})\in\Delta^{n-1}$, and we set $\lVert w\rVert=\max_i\lvert w_i\rvert$.

\begin{definition}\label{def:figure}
A \emph{Hartogs figure} in $\Delta^n$, $n\ge2$, is a set of the form
\[
\cH=\{(z,w)\in\Delta^n:\lvert z\rvert>a\text{ or }\lVert w\rVert<b\},\qquad 0<a,b<1.
\]
\end{definition}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=3.6,font=\small]
\fill[gray!25] (0,0) rectangle (1,0.35);
\fill[gray!25] (0.45,0) rectangle (1,1);
\draw (0,0) rectangle (1,1);
\draw (0,0.35) -- (0.45,0.35) -- (0.45,1);
\draw[dashed] (0,0.75) -- (0.75,0.75) -- (0.75,0);
\node at (0.72,0.88) {$\cH$};
\node at (0.22,0.55) {$\rho\Delta^n$};
\draw[->] (0,0) -- (1.18,0) node[right] {$\lvert z\rvert$};
\draw[->] (0,0) -- (0,1.15) node[above] {$\lVert w\rVert$};
\node[below] at (0.45,0) {$a$};
\node[below] at (0.75,0) {$\rho$};
\node[below] at (1,0) {$1$};
\node[left] at (0,0.35) {$b$};
\node[left] at (0,0.75) {$\rho$};
\node[left] at (0,1) {$1$};
\end{tikzpicture}
\caption{A Hartogs figure $\cH$ (shaded) in the polydisc $\Delta^n$ and a smaller polydisc $\rho\Delta^n$ with $\rho>\max(a,b)$ (dashed), drawn in the radii $\lvert z\rvert$ and $\lVert w\rVert$.}
\label{fig:hartogs}
\end{figure}

\Cref{fig:hartogs} shows a figure and a smaller polydisc $\rho\Delta^n$ of the kind used in the estimates.
Every holomorphic function on $\cH$ extends to $\Delta^n$.
Indeed, its Laurent coefficients of negative order in $z$ on $\{\lvert z\rvert>a\}$ are holomorphic in $w\in\Delta^{n-1}$ and vanish for $\lVert w\rVert<b$, so they vanish identically.
Hypersurfaces are controlled by the figure as well.

\begin{lemma}\label{lem:hypersurfaces-meet}
Let $\cH\subset\Delta^n$ be a Hartogs figure with parameters $a,b$, and let $\max(a,b)<\sigma<1$.
There is a compact set $L\subset\cH$ that meets every hypersurface of $\Delta^n$ that meets $\sigma\overline\Delta^n$.
Every nonempty hypersurface of $\sigma\Delta^n$ meets $\cH$.
\end{lemma}

\begin{proof}
Choose $a<a'<\sigma<\sigma'<1$ and $0<b'<b$, and let $L$ be the set of all $(z,w)\in\sigma'\overline\Delta^n$ with $\lvert z\rvert\ge a'$ or $\lVert w\rVert\le b'$.
Let $Z$ be a hypersurface of $\Delta^n$ that meets $\sigma\overline\Delta^n$ but not $L$.
Then $\lvert z\rvert<a'$ on $Z\cap\sigma'\Delta^n$, so the projection of $Z\cap\sigma'\Delta^n$ to the polydisc $\sigma'\Delta^{n-1}$ of the variable $w$ is proper with finite fibers.
Its image is closed.
It is also open, because the isolated zeros in $z$ of a local equation of $Z$ persist for nearby $w$.
Since the image is nonempty, it is all of $\sigma'\Delta^{n-1}$ and contains points with $\lVert w\rVert\le b'$, which is a contradiction.
For the second statement, let $Z$ be a nonempty hypersurface of $\sigma\Delta^n$ that does not meet $\cH$.
Then $\lvert z\rvert\le a$ and $\lVert w\rVert\ge b$ on $Z$, and the same argument with $\sigma$ in place of $\sigma'$ gives a contradiction.
\end{proof}

\subsection{The selection lemma}\label{subsec:selection}
The Taylor coefficients of a spray in the fiber variables depend on the choice of frames.
The following fact, a lemma of the companion paper, replaces them by meromorphic functions on $X$.
A \emph{fiber polynomial} on a holomorphic vector bundle $F\to X$ is a holomorphic function on $F$ whose restrictions to the fibers are polynomials of bounded degree, and $\cM(X)$ denotes the field of meromorphic functions on a connected complex manifold $X$.

\begin{fact}[{\cite[Lemma~2.1]{AdR}}]\label{fact:selection}
Let $F\to X$ be a holomorphic vector bundle over a connected complex manifold, and let $p_1,p_2,\dots$ be fiber polynomials on $F$.
Let $V_1,V_2,\dots$ be connected open sets that cover $X$ and over which $F$ is trivial.
For each $i$, let finitely many fiber polynomials on $F|_{V_i}$, none of them identically zero, be given.
There are a monic separable polynomial $R$ over $\cM(X)$ of degree $\delta\ge1$ and polynomials $b_1,b_2,\dots$ over $\cM(X)$ of degree less than $\delta$ with the following properties.
\begin{enumerate}
\item\label{it:fact-field} For every $i$ and every root $\lambda$ of $R$ in an algebraic closure of $\cM(V_i)$, there is a vector $g$ of $F|_{V_i}$ with coordinates in this closure such that $p_j(g)=b_j(\lambda)$ for all $j$ and the polynomials given on $F|_{V_i}$ do not vanish at $g$. Outside a proper analytic subset of $V_i$, the coefficients of $R$ and of all $b_j$ are holomorphic, the roots of $R$ are simple, and for a suitable choice of one such vector $g$ for each root, near every point the roots and the coordinates of these vectors are represented by holomorphic functions, that is, by their images under a homomorphism over $\cM(V_i)$ from the field that they generate to the field of germs of meromorphic functions.
\item\label{it:fact-points} Let $P$ be the union of a given hypersurface of $X$ and the poles of the reciprocal of the discriminant of $R$ and of all coefficients of $R,b_1,b_2,\dots$. Then $P$ is a hypersurface. For $x\in X\setminus P$, the roots of $R$ at $x$ and the numbers $b_j(x,\lambda)$ are obtained by evaluating the coefficients at $x$. Let $\Sigma$ be the closure of the union of $P$ and the set of all $x\in X\setminus P$ such that, for some root $\lambda$ of $R$ at $x$, no $g\in F_x$ satisfies $p_j(g)=b_j(x,\lambda)$ for all $j$. Then $\Sigma$ is a proper analytic subset of $X$.
\end{enumerate}
\end{fact}

We apply the lemma to a component of a Riemann domain over a polydisc, and we show that the coefficients of $R$ and $b_j$ come from meromorphic functions on the polydisc.
Points over the same point of the polydisc then have the same values $b_j$, while the vectors $g$ may differ.
\section{Estimates and maps along analytic sets}\label{sec:taylor}
In this section, we extend the normalized Taylor coefficients of sprays from a Hartogs figure to the polydisc, and we use them to construct maps into the polydisc that are given by the sprays outside an analytic set of centers.
The main result is \cref{prop:along}, which provides such maps along an analytic set on which the coefficients may have poles.

\subsection{The setting}\label{subsec:setting}
Let $\pi\colon X\to Y$ be a Riemann domain of dimension $n\ge2$, let $\Phi\colon\Delta^n\to Y$ be a biholomorphic map onto an open set, and let $\cH\subset\Delta^n$ be a Hartogs figure with parameters $a,b$.
Let $F\subset\cH$ be countably thin of order two in $\cH$, and suppose that $\Phi|_{\cH\setminus F}$ lifts to $X$, that is, there is a holomorphic map $\gamma\colon\cH\setminus F\to X$ with $\pi\circ\gamma=\Phi$.
By \cref{fact:removal}\ref{it:rem-connected}, $\cH\setminus F$ is connected.
Let $C$ be the connected component of $\pi^{-1}(\Phi(\Delta^n))$ that contains $\gamma(\cH\setminus F)$, and let
\[
\varpi=\Phi^{-1}\circ\pi\colon C\to\Delta^n .
\]
This map is locally biholomorphic, and $\varpi\circ\gamma=\mathrm{id}$.

Let $s_i\colon E_i\to X$, $1\le i\le k$, be sprays that dominate jointly at some point of $C$.
Let $E$ be the restriction of $E_1\oplus\dots\oplus E_k$ to $C$, let $r$ be its rank, and let $\mathrm{pr}_i\colon E\to E_i$ be the projections.
For $x\in C$ and a linear map $g\colon\C^r\to E_x$, consider the Taylor expansions at $v=0$ of
\begin{equation}\label{eq:taylor}
\varpi(s_i(\mathrm{pr}_i\,gv))-\varpi(x),\qquad v\in\C^r,\quad 1\le i\le k .
\end{equation}
Let $p_1,p_2,\dots$ be the coefficients of all monomials in $v$ in all components of these expansions, and let $m_j\ge1$ be the degree of the monomial that belongs to $p_j$.
Then $p_j$ is a fiber polynomial on $\operatorname{Hom}(\C^r,E)$, homogeneous of degree $m_j$ on the fibers.

The sprays enter the proofs only through the following notion.
Let $U\subset\C^d$ be a ball around $0$, and let $\Gamma_1,\dots,\Gamma_k\colon U\to\Delta^n$ be holomorphic maps.
We say that $(\Gamma_i)$ is \emph{realized} at a point $q\in C$ if there is a linear map $L\colon\C^d\to E_q$ such that
\begin{equation}\label{eq:realized}
\varpi(s_i(\mathrm{pr}_i\,Lu))=\Gamma_i(u)
\end{equation}
for all $i$ and all $u$ close to $0$.
Then \eqref{eq:realized} holds for all $u\in U$, and in particular
\begin{equation}\label{eq:stays}
s_i(\mathrm{pr}_i\,Lu)\in C\qquad(u\in U,\ 1\le i\le k).
\end{equation}
Indeed, $s_i$ is defined on all of $E_i$, so $\pi(s_i(\mathrm{pr}_i\,Lu))=\Phi(\Gamma_i(u))$ on $U$ by the identity theorem.
Hence $u\mapsto s_i(\mathrm{pr}_i\,Lu)$ maps $U$ into a connected subset of $\pi^{-1}(\Phi(\Delta^n))$ that contains $q$.

\subsection{Extension of the Taylor coefficients}\label{subsec:data}
We choose $n$ columns of the matrix of the sum of the linear parts of \eqref{eq:taylor} such that their minor $h$ is not identically zero.
This is possible, since the sprays dominate jointly at some point of $C$.
The minor $h$ is a polynomial with constant coefficients in the $p_j$.
Let $V_1,V_2,\dots$ be connected open sets that cover $C$, over which $E$ is trivial and on which $\varpi$ is injective. We index them by $\alpha$, since $i$ is the index of the spray.
Since $C$ is connected, $h$ is not identically zero over any $V_\alpha$.

\begin{lemma}\label{lem:data}
Let $\max(a,b)<\rho<1$.
There are a monic separable polynomial $R$ of degree $\delta\ge1$ and polynomials $b_j=\sum_{l<\delta}b_{j,l}\lambda^l$ over $\cM(\Delta^n)$, a holomorphic function $f\not\equiv0$ on $\Delta^n$, an integer $N\ge1$, a constant $\Lambda$ and a proper analytic subset $\Sigma$ of $C$ with the following properties.
\begin{enumerate}
\item\label{it:data-bounds} On $\rho\Delta^n\setminus\{f=0\}$, the coefficients of $R$ and of all $b_j$ are holomorphic, and the roots of $R$ are simple. The products of $f^N$ with the coefficients of $R$ and the functions $f^{Nm_j}b_{j,l}$ extend holomorphically to $\rho\Delta^n$, and $\lvert f^{Nm_j}b_{j,l}\rvert\le\Lambda^{m_j}$ there for all $j,l$.
\item\label{it:data-realized} Let $q\in C\setminus\Sigma$ be a point such that $x=\varpi(q)$ lies in $\rho\Delta^n\setminus\{f=0\}$. Then for every root $\lambda$ of $R$ at $x$ there is a linear map $g\colon\C^r\to E_q$ with $p_j(g)=b_j(x,\lambda)$ for all $j$.
\item\label{it:data-rank} If $x\in\rho\Delta^n$, $f(x)\ne0$ and $\lambda$ is a root of $R$ at $x$, then the value of $h$ is not zero when $b_j(x,\lambda)$ is substituted for $p_j$.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply \cref{fact:selection} to the bundle $\operatorname{Hom}(\C^r,E)$ over $C$ and the sequence $(p_j)$, where $h$ and $\det g$ are given over each $V_\alpha$.
Write $h(b(\lambda))$ for the value of $h$ with $b_j(\lambda)$ in place of $p_j$, and let $\chi$ be the product of $h(b(\lambda))$ over all roots $\lambda$ of $R$.
Then $\chi$ is a nonzero element of $\cM(C)$.
Let $P$ and $\Sigma$ be the sets of \cref{fact:selection}\ref{it:fact-points}, where the given hypersurface consists of the poles of $1/\chi$.
We call the coefficients of $R$ and of all $b_j$, the reciprocal of the discriminant of $R$, and $1/\chi$ the \emph{data}.
They are holomorphic on $C\setminus P$.

\emph{Extension.}
The pullbacks of the data under $\gamma$ are meromorphic on the domain $\cH\setminus F$ in $\C^n$, so they are quotients of holomorphic functions on $\cH\setminus F$ \cite[Proposition~1]{KS67}.
These functions extend to $\cH$ by \cref{fact:removal}\ref{it:rem-functions} and then to $\Delta^n$.
Hence the data are given by meromorphic functions on $\Delta^n$, composed with $\varpi$.
This holds on all of $C$ by the identity theorem, because it holds on the open set $\gamma(\cH\setminus F)$.
We use the same letters for the functions on $\Delta^n$.

\emph{Poles.}
Let $\rho<\sigma<1$, and let $Z$ be an irreducible hypersurface of $\Delta^n$ that meets $\sigma\overline\Delta^n$ and along which one of the data has a pole.
The closure $P_\cH$ of $\gamma^{-1}(P)$ in $\cH$ is a hypersurface of $\cH$ by \cref{fact:removal}\ref{it:rem-sets}.
It contains $Z\cap\cH$, because $F$ contains no nonempty relatively open subset of $Z$.
By \cref{lem:hypersurfaces-meet}, $Z$ meets a compact subset of $\cH$ that does not depend on $Z$.
Only finitely many irreducible components of $P_\cH$ meet this compact set, and different hypersurfaces $Z$ contain different components.
Hence there are only finitely many such hypersurfaces $Z$.
Each of them is contained in the zero set of a denominator, so there is a holomorphic function $f\not\equiv0$ on $\Delta^n$ that vanishes on all of them.

We claim that the pole order of $b_{j,l}$ along $Z$ is at most $N'm_j$ with an integer $N'$ that does not depend on $j$ and $l$.
It can be computed near a general point of $\gamma(Z\cap(\cH\setminus F))$ in some $V_\alpha$.
Let $t=0$ be a local equation of $\varpi^{-1}(Z)$ there.
As in the proof of \cite[Lemma~3.3(b)]{AdR}, the roots of $R$, the coordinates of the vectors $g$ in \cref{fact:selection}\ref{it:fact-field} and the entries of the inverse of the Vandermonde matrix of the roots are finitely many algebraic elements over $\cM(V_\alpha)$, so they are $O(\lvert t\rvert^{-N_0})$ for some $N_0\ge1$.
Since $p_j$ is homogeneous of degree $m_j$, interpolation gives $b_{j,l}=O(\lvert t\rvert^{-N_0(m_j+1)})$, and $N'=2N_0$ has the required property.
Therefore, we can choose $N$ such that the functions $f^{Nm_j}b_{j,l}$ and the products of $f^N$ with the coefficients of $R$ are holomorphic on $\sigma\Delta^n$.

\emph{Bounds.}
Near a point of $V_\alpha$ outside a proper analytic subset, the vectors $g$ are holomorphic and bounded.
By Cauchy's estimates for \eqref{eq:taylor} and interpolation, we have $\lvert b_{j,l}\rvert\le\Lambda^{m_j}$ there for all $j,l$, with a constant $\Lambda$ that depends on the point.
Hence the functions $f^{Nm_j}b_{j,l}$ satisfy such bounds near every point of $(\cH\setminus F)\cap\sigma\Delta^n$ outside a set that is locally contained in a nowhere dense analytic set.
By \cite[Lemma~3.2]{AdR}, which is a consequence of the maximum principle, they satisfy them near every point of $(\cH\setminus F)\cap\sigma\Delta^n$, and by \cref{fact:removal}\ref{it:rem-functions} near every point of $\cH\cap\sigma\Delta^n$.
Let $\rho<\rho'<\sigma$.
The set of all $(z,w)$ with $\lvert z\rvert=\rho'$ and $\lVert w\rVert\le\rho$ is a compact subset of $\cH\cap\sigma\Delta^n$, so one constant $\Lambda$ suffices on it.
The maximum principle in $z$ gives the bounds in \ref{it:data-bounds} on $\rho\Delta^n$.

The other statements in \ref{it:data-bounds} hold because all poles of the data in $\rho\Delta^n$ lie in $\{f=0\}$.
Since $1/\chi$ is one of the data, this also gives \ref{it:data-rank}.
Finally, \ref{it:data-realized} follows from the definition of $\Sigma$, since $\Sigma$ contains $P$.
\end{proof}

For $1\le i\le k$ and $m\ge1$, let $Q_{i,m}(x,\lambda;v)\in\C^n$ be the homogeneous polynomial of degree $m$ in $v\in\C^r$ with the coefficients $b_j(x,\lambda)$ in place of the coefficients $p_j$ of \eqref{eq:taylor}.

\begin{lemma}\label{lem:off-poles}
Let $c\in\rho\Delta^n$ with $f(c)\ne0$, and let $\lambda(x)$ be a holomorphic root of $R$ near $c$.
Then
\[
G_i(x,v)=x+\sum_{m\ge1}Q_{i,m}(x,\lambda(x);v),\qquad 1\le i\le k,
\]
defines holomorphic maps from a neighborhood of $(c,0)$ in $\Delta^n\times\C^r$ to $\Delta^n$.
The derivative $\sum_i\partial_vG_i(c,0)$ has rank $n$.
For $x$ near $c$, the maps $G_i(x,\cdot)$ on a fixed ball are realized at every $q\in C\setminus\Sigma$ with $\varpi(q)=x$.
\end{lemma}

\begin{proof}
The number of monomials of degree $m$ grows polynomially in $m$, so the series converges by \cref{lem:data}\ref{it:data-bounds}.
The rank is $n$ by \cref{lem:data}\ref{it:data-rank}.
The maps $G_i(x,\cdot)$ are realized with $L=g$ as in \cref{lem:data}\ref{it:data-realized}, since both sides of \eqref{eq:realized} have the same Taylor coefficients.
\end{proof}

\subsection{Maps along an analytic set}\label{subsec:along}
At a point $c$ with $f(c)=0$, the maps of \cref{lem:off-poles} need not exist.
We now show that along an analytic set $W$ on which the sprays dominate jointly at some point, one can restore them by a linear change of the variable $v$ that depends on the distance from $W$.

\begin{proposition}\label{prop:along}
Let $\max(a,b)<\rho<1$, and let $f$ and $\Sigma$ be as in \cref{lem:data}. Let $W$ be an irreducible analytic subset of $\rho\Delta^n$ with $0<\dim W<n$, and suppose that the sprays $s_1,\dots,s_k$ dominate jointly at a point $q_0\in C$ with $\varpi(q_0)\in W$.
Let $J\subset\rho\Delta^n$ be a countable union of nowhere dense sets.
There are a proper analytic subset $W'$ of $W$ that contains the singular points of $W$, a vector $v_0\in\C^n$ and an integer $e\ge1$ such that every $c\in W\setminus W'$ has the following properties.
\begin{enumerate}
\item\label{it:along-maps} The vector $v_0$ is not tangent to $W$ at $c$. There are a neighborhood $\Omega$ of $(c,0)$ in $W_{\mathrm{reg}}\times\C$, a ball $U\subset\C^n$ around $0$ and holomorphic maps $G_i\colon\Omega\times U\to\Delta^n$ with
\begin{equation}\label{eq:along}
G_i(w,t,0)=w+t^ev_0,\qquad\sum_{i=1}^k\partial_uG_i(w,0,0)=\mathrm{id}.
\end{equation}
\item\label{it:along-realized} For $(w,t)\in\Omega$ with $t\ne0$, the maps $G_i(w,t,\cdot)$ are realized at every $q\in C\setminus\Sigma$ with $\varpi(q)=w+t^ev_0$.
\item\label{it:along-dense} The set of all $(w,t)\in\Omega$ with $w+t^ev_0\notin J$ is dense in $\Omega$.
\end{enumerate}
\end{proposition}

The idea of the proof is as follows.
Near $\varpi(q_0)$, the sprays themselves have the required properties, and a comparison with the normalized Taylor coefficients shows that the coefficients become regular at $t=0$ after a substitution $v=T(t)u$, where $T(t)$ is a matrix whose entries are Laurent polynomials in $t$.
The conditions on $T(t)$ are algebraic equations over the field of meromorphic functions on $W$.
Therefore, they can be solved near every point of $W$ outside a proper analytic subset.

\begin{proof}
Joint domination is an open condition, so we may assume that $\varpi(q_0)$ is a smooth point of $W$.

\emph{Choice of the direction.}
Choose $\alpha$ with $q_0\in V_\alpha$, and write $V=V_\alpha$.
Let $\omega$ be a primitive element of the field generated over $\cM(V)$ by the roots of $R$, the coordinates of one vector $g$ as in \cref{fact:selection}\ref{it:fact-field} for each root, and the reciprocals of the determinants $\det g$.
Let $S\subset V$ be the hypersurface consisting of the poles of the coefficients of the minimal polynomial of $\omega$, of the reciprocal of its discriminant, and of the coefficients of the expressions for the generators as polynomials in $\omega$.
Near every point of $V\setminus S$, the minimal polynomial of $\omega$ has holomorphic roots, and each of them makes the generators holomorphic.

We add to $J$ the zero set of $f$, the set $\varpi(\Sigma)$, the set $\varpi(S)$ and the zero sets of denominators of all data in the proof of \cref{lem:data}, written as quotients of holomorphic functions on $\Delta^n$.
Then $J$ is still a countable union of nowhere dense sets.
Let $(w_\mu,\tau_\mu)$ be a dense sequence in $W_{\mathrm{reg}}\times\C^*$.
For each $\mu$, the vectors $v_0$ with $w_\mu+\tau_\mu v_0\in J$ form a countable union of nowhere dense sets.
By Baire's theorem, there is a vector $v_0$ that is not tangent to $W$ at $\varpi(q_0)$ and such that $w_\mu+\tau_\mu v_0\notin J$ for all $\mu$.
This gives \ref{it:along-dense} for every $e\ge1$, since the map $(w,t)\mapsto(w,t^e)$ is open and the pairs $(w_\mu,\tau_\mu)$ are dense.
It also follows that the pullback of each of the denominators and of $f$ under the map $(w,\tau)\mapsto w+\tau v_0$ is not identically zero near $\tau=0$.

\emph{Solution near one point.}
We identify $V$ with $\varpi(V)$. After shrinking $V$ around $q_0$, there is a holomorphic family of linear maps $L(x)\colon\C^n\to E_x$, $x\in V$, such that the sum of the linear parts of \eqref{eq:taylor} is equal to $u$ if $gv=L(x)u$.
This holds because the sprays dominate jointly at $q_0$.
Consider the points $w+\tau v_0$ with $w\in W$ near $\varpi(q_0)$ and $\tau$ small.
They lie in $\varpi(V)$, and by the choice of $v_0$ they do not all lie in $\varpi(S)\cup\{f=0\}$.
Let $\varphi=0$ be a local equation of the hypersurface $\varpi(S)\cup\{f=0\}$. The expansion of $\varphi(w+\tau v_0)$ in $\tau$ has a first coefficient that is not identically zero in $w$.
Hence there are a coordinate ball $O\subset W_{\mathrm{reg}}$ and $\varepsilon>0$ such that $w+\tau v_0\in\varpi(V)\setminus(\varpi(S)\cup\{f=0\})$ for $w\in O$ and $0<\lvert\tau\rvert<\varepsilon$.

Let $e$ be divisible by $\delta!$ and by the factorial of the degree of $\omega$, and set
\[
x(w,t)=w+t^ev_0 .
\]
Continuation around $\tau=0$ permutes the roots of the minimal polynomial of $\omega$ at the points $w+\tau v_0$.
Hence each root becomes a single-valued holomorphic function of $(w,t)$ for $w\in O$ and $0<\lvert t\rvert<\varepsilon^{1/e}$.
Since the coefficients of this minimal polynomial have at most poles at $t=0$, so do the roots and the generators, after shrinking $O$.
In this way we obtain a root $\lambda_0(w,t)$ of $R$ and an invertible $r\times r$ matrix $g_0(w,t)$, both meromorphic with poles only at $t=0$, such that $p_j(g_0)=b_j(x(w,t),\lambda_0)$ for all $j$. The inverse $g_0^{-1}$ is also meromorphic with poles only at $t=0$.
Here we use a frame of $E$ over $V$.
Truncate the Laurent expansion of $g_0^{-1}L(x(w,t))$ at a sufficiently high power of $t$.
We obtain an $r\times n$ matrix $T_0(w,t)$ of Laurent polynomials in $t$ with
\[
g_0T_0=L(x(w,t))+O(t).
\]
The polynomial $Q_{i,m}(x(w,t),\lambda_0;T_0u)$ is the homogeneous part of degree $m$ in $u$ of $\varpi(s_i(\mathrm{pr}_i\,g_0T_0u))$.
Since $g_0T_0$ is holomorphic at $t=0$, so are these polynomials for all $i$ and $m$, and $\sum_iQ_{i,1}(x(w,t),\lambda_0;T_0u)=u$ at $t=0$.

\emph{Equations over a field.}
Let $\mathbb K$ be the field of fractions of the ring of holomorphic functions on the irreducible analytic set $W$.
For every smooth point $c$ of $W$, it is a subfield of the field $\mathbb F_c$ of germs at $c$ of meromorphic functions on $W$.
By the choice of $v_0$, substituting $x=w+t^ev_0$ and expanding in $t$ maps the coefficients of $R$ and all $b_{j,l}$ to elements of $\mathbb K((t))$.
Hence $R$ becomes a separable polynomial over $\mathbb K((t))$.

Fix a point $c_0\in O$.
The root $\lambda_0$ is an element of $\mathbb F_{c_0}((t))$.
Let $\overline{\mathbb K}$ be the algebraic closure of $\mathbb K$ in an algebraic closure of $\mathbb F_{c_0}$.
By the theorem of Puiseux, $R$ splits into linear factors over the union of the fields $\overline{\mathbb K}((t^{1/d}))$, $d\ge1$, so the coefficients of $\lambda_0$ lie in $\overline{\mathbb K}$.
The automorphisms of $\overline{\mathbb K}$ over $\mathbb K$ act on the coefficients and map $\lambda_0$ to roots of $R$.
Hence $\lambda_0$ has at most $\delta$ images, and all its coefficients lie in a finite extension $\mathbb K'$ of $\mathbb K$.

Consider $r\times n$ matrices $T=\sum_\nu T_\nu t^\nu$ with the same finite range of exponents $\nu$ as $T_0$.
The conditions
\begin{equation}\label{eq:laurent}
\begin{aligned}
&\text{the coefficient of }t^{-l}\text{ in }Q_{i,m}(x(w,t),\lambda_0;Tu)\text{ is zero}\quad(l,m\ge1,\ 1\le i\le k),\\
&\text{the coefficient of }t^0\text{ in }\textstyle\sum_iQ_{i,1}(x(w,t),\lambda_0;Tu)\text{ is }u
\end{aligned}
\end{equation}
are polynomial equations over $\mathbb K'$ for the finitely many entries of the matrices $T_\nu$.
They have the solution $T_0$ over the larger field $\mathbb F_{c_0}$.
By Hilbert's Nullstellensatz, they have a solution $T$ over a finite extension $\mathbb K''$ of $\mathbb K'$.

\emph{The exceptional set.}
Let $\theta$ be a primitive element of $\mathbb K''$ over $\mathbb K$, and express the entries of the matrices $T_\nu$ as polynomials in $\theta$ over $\mathbb K$.
Let $W'$ be the union of the following sets: the singular points of $W$ and the smooth points at which $v_0$ is tangent to $W$; the zeros of the first coefficient that does not vanish identically in the expansion of $f(w+\tau v_0)$ in $\tau$; the zeros of denominators of the coefficients of the minimal polynomial of $\theta$, of the reciprocal of its discriminant, and of the coefficients of the expressions for the $T_\nu$.
This is a proper analytic subset of $W$.
We do not have to exclude anything for the infinitely many coefficients of $\lambda_0$.

Let $c\in W\setminus W'$.
The minimal polynomial of $\theta$ has a holomorphic root near $c$.
It defines an embedding of $\mathbb K''$ into $\mathbb F_c$ over $\mathbb K$, and the images of the matrices $T_\nu$ are holomorphic near $c$.
Let $\lambda_1\in\mathbb F_c((t))$ be the image of $\lambda_0$.
It is a root of $R$, and \eqref{eq:laurent} holds for the images of $T$ and $\lambda_0$.
On the other hand, there are a coordinate ball $O_c\subset W$ around $c$ and $\varepsilon>0$ such that $x(w,t)\in\rho\Delta^n$ and $f(x(w,t))\ne0$ for $w\in O_c$ and $0<\lvert t\rvert<\varepsilon$.
On this set, the $\delta$ roots of $R$ are simple, and by the choice of $e$ they are single-valued holomorphic functions.
By \cref{lem:data}\ref{it:data-bounds}, they have at most poles at $t=0$.
Their expansions are $\delta$ different roots of $R$ in $\mathbb F_c((t))$, so $\lambda_1$ is the expansion of one of them, which we denote by $\lambda(w,t)$.

\emph{Convergence.}
The coefficients in $u$ of
\begin{equation}\label{eq:substituted}
Q_{i,m}(x(w,t),\lambda(w,t);T(w,t)u)
\end{equation}
are holomorphic for $w\in O_c$ and $0<\lvert t\rvert<\varepsilon$ and have at most poles at $t=0$, by \cref{lem:data}\ref{it:data-bounds}.
Their Laurent coefficients of negative order in $t$ are holomorphic on $O_c$ and vanish near $c$ by \eqref{eq:laurent}, so they vanish on $O_c$.
Hence \eqref{eq:substituted} extends holomorphically to $t=0$, and the sum over $i$ for $m=1$ equals $u$ at $t=0$.
After shrinking $O_c$ and $\varepsilon$, \cref{lem:data}\ref{it:data-bounds} bounds \eqref{eq:substituted} by $\Lambda_1^m\lVert u\rVert^m$ on a circle $\lvert t\rvert=\varepsilon'<\varepsilon$ with a constant $\Lambda_1$, and by the maximum principle the same bound holds for $\lvert t\rvert\le\varepsilon'$.
Therefore, the series
\[
G_i(w,t,u)=x(w,t)+\sum_{m\ge1}Q_{i,m}(x(w,t),\lambda(w,t);T(w,t)u)
\]
converge near $(c,0,0)$ and define holomorphic maps with values in $\Delta^n$ that satisfy \eqref{eq:along}.

If $t\ne0$ and $q\in C\setminus\Sigma$ with $\varpi(q)=x(w,t)$, take $g$ as in \cref{lem:data}\ref{it:data-realized} for the root $\lambda(w,t)$.
Then $G_i(w,t,\cdot)$ is realized at $q$ with $L=g\,T(w,t)$.
\end{proof}
\section{Lifts of Hartogs figures}\label{sec:lifted}
In this section, we show that a Hartogs figure that lifts to a Riemann domain determines a component of the domain with only one sheet, and that this component omits only an analytic set.
The result is \cref{prop:lifted-figure}.

Throughout this section, $\pi\colon X\to Y$, $\Phi$, $\cH$, $F$, $\gamma$, $C$ and $\varpi$ are as in \cref{subsec:setting}, and we assume that the set of points of $X$ at which no spray on $X$ dominates is discrete.
Since domination is an open condition, this set is closed, so it has no accumulation point in $X$.
We use the results of \cref{sec:taylor} for one spray $s\colon E\to X$ at a time, that is, for $k=1$, and omit the index $i$.

\subsection{Sections over balls}\label{subsec:sections}
By a \emph{section} over an open set $O\subset\Delta^n$ we mean a holomorphic map $\eta\colon O\to C$ with $\varpi\circ\eta=\mathrm{id}$.
The next lemma gives sections over a ball that does not depend on the sheet.

\begin{lemma}\label{lem:sections}
Let $\Omega$ be a complex manifold, let $U\subset\C^n$ be a ball around $0$, and let $G\colon\Omega\times U\to\Delta^n$ be a holomorphic map such that $\partial_uG(\zeta_0,0)$ is invertible for some $\zeta_0\in\Omega$.
There are a ball $D$ around $G(\zeta_0,0)$ and a neighborhood $\Omega'$ of $\zeta_0$ with the following property.
If $\zeta\in\Omega'$ and $G(\zeta,\cdot)$ is realized at a point $q\in C$ by a spray $s$ on $X$ and $\varpi(q)=G(\zeta,0)$, then $G(\zeta,0)\in D$, and there is a section over $D$ through $q$.
\end{lemma}

\begin{proof}
By the implicit function theorem, there are $D$, $\Omega'$ and a holomorphic map $u\colon\Omega'\times D\to U$ such that $G(\zeta,0)\in D$, $G(\zeta,u(\zeta,y))=y$ and $u(\zeta,G(\zeta,0))=0$.
If $L$ is a linear map as in \eqref{eq:realized}, then $y\mapsto s(L\,u(\zeta,y))$ is a section over $D$ by \eqref{eq:stays}, and it takes the value $q$ at $\varpi(q)$.
\end{proof}

\begin{lemma}\label{lem:evenly}
Let $D\subset\Delta^n$ be a ball such that the points of $\varpi^{-1}(D)$ that lie on sections over $D$ are dense in $\varpi^{-1}(D)$.
Then $\varpi^{-1}(D)$ is a disjoint union of images of sections over $D$.
\end{lemma}

\begin{proof}
Let $q\in\varpi^{-1}(D)$.
There is a section $\eta$ over a ball $D'\subset D$ with $q\in\eta(D')$.
The open set $\eta(D')$ contains a point that lies on a section over $D$.
This section agrees with $\eta$ on $D'$ by the identity theorem, so $q$ lies on it.
The images of sections over $D$ are open, and two of them are equal or disjoint, again by the identity theorem.
\end{proof}

\subsection{The number of sheets and the missing set}\label{subsec:one-sheet}
The two lemmas show that $\varpi$ is a covering outside a small set.

\begin{lemma}\label{lem:one-sheet}
The map $\varpi\colon C\to\Delta^n$ is injective, and for $\max(a,b)<\rho<1$ the set $\rho\Delta^n\setminus\varpi(C)$ is contained in an analytic subset of $\rho\Delta^n$ of codimension at least two.
\end{lemma}

\begin{proof}
Let $\max(a,b)<\rho<1$.
There is a spray $s$ on $X$ that dominates at some point of $C$.
Let $f$ and $\Sigma$ belong to $s$ as in \cref{lem:data}.

Let $c\in\rho\Delta^n$ with $f(c)\ne0$.
We apply \cref{lem:off-poles} and restrict the variable $v$ to $n$ coordinates in which $\partial_vG(c,0)$ is invertible.
By \cref{lem:sections}, with $x$ as the parameter $\zeta$, there are a ball around $c$ and a neighborhood of $c$ such that every point of $C\setminus\Sigma$ over the neighborhood lies on a section over the ball. If $D$ is a ball around $c$ that is contained in both, then every point of $\varpi^{-1}(D)\setminus\Sigma$ lies on a section over $D$.
Since $\Sigma$ is nowhere dense, \cref{lem:evenly} applies.

Now let $W$ be an irreducible component of $\{f=0\}\cap\rho\Delta^n$.
By \cref{lem:hypersurfaces-meet}, $W$ meets $\cH$, and since $F$ contains no nonempty relatively open subset of $W$, the map $\gamma$ is defined on a nonempty relatively open subset of $W$.
Its image under $\gamma$ is not discrete, since $n-1\ge1$, so there is a point $q_0\in\varpi^{-1}(W)$ at which some spray $s'$ on $X$ dominates.
Apply \cref{prop:along} to $s'$, $W$ and $J=\varnothing$, and let $W'$ be the resulting analytic subset of $W$.
Let $\Sigma'$ be the set $\Sigma$ that belongs to $s'$.

Let $c\in W\setminus W'$, and let $D$ and $\Omega'$ be as in \cref{lem:sections} for the map $G$ of \cref{prop:along} and $\zeta_0=(c,0)$.
Since $v_0$ is not tangent to $W$ at $c$, the map $(w,\tau)\mapsto w+\tau v_0$ is locally biholomorphic at $(c,0)$.
Hence there is a ball $D'\subset D$ around $c$ such that every point of $D'\setminus W$ has the form $w+t^ev_0$ with $(w,t)\in\Omega'$ and $t\ne0$.
By \cref{prop:along}\ref{it:along-realized}, every point of $\varpi^{-1}(D'\setminus W)\setminus\Sigma'$ lies on a section over $D$, and in particular on one over $D'$.
These points are dense in $\varpi^{-1}(D')$, so \cref{lem:evenly} applies to $D'$.

Let $A_\rho$ be the union of the sets $W'$ over all irreducible components $W$ of $\{f=0\}\cap\rho\Delta^n$.
It is an analytic subset of $\rho\Delta^n$ of codimension at least two.
We have shown that every point of $\rho\Delta^n\setminus A_\rho$ has a neighborhood $D$ such that $\varpi^{-1}(D)$ is a disjoint union of images of sections over $D$, possibly empty.
Since $\rho\Delta^n\setminus A_\rho$ is connected and contains points of $\varpi(C)$, the map $\varpi$ is a covering over $\rho\Delta^n\setminus A_\rho$.
The complement of an analytic set of codimension at least two in $\rho\Delta^n$ is simply connected.
Hence $\varpi$ maps every connected component of the covering space biholomorphically onto $\rho\Delta^n\setminus A_\rho$.

Let $C'$ be a connected component of $\varpi^{-1}(\rho\Delta^n)$.
The set $C'\setminus\varpi^{-1}(A_\rho)$ is connected, so $\varpi$ is injective on it.
If $\varpi$ took the same value at two different points of $C'$, then it would also do so at points of $C'\setminus\varpi^{-1}(A_\rho)$ near them.
Hence $\varpi$ is injective on $C'$.
Any two points of $C$ are joined by a path in $C$, and the image of this path lies in $\rho\Delta^n$ for some $\rho<1$.
Therefore, both points lie in the same component $C'$, and $\varpi$ is injective on $C$.
Moreover, $\rho\Delta^n\setminus\varpi(C)$ is contained in $A_\rho$.
\end{proof}

It remains to show that the missing set is itself analytic.

\begin{proposition}\label{prop:lifted-figure}
Let $\pi\colon X\to Y$, $\Phi$, $\cH$, $F$, $\gamma$, $C$ and $\varpi$ be as in \cref{subsec:setting}, and suppose that the set of points of $X$ at which no spray on $X$ dominates is discrete.
Then $\varpi\colon C\to\Delta^n$ is injective, and $\Delta^n\setminus\varpi(C)$ is an analytic subset of $\Delta^n$ of codimension at least two.
\end{proposition}

\begin{proof}
By \cref{lem:one-sheet}, $\varpi$ is injective.
It remains to show that $M=\rho\Delta^n\setminus\varpi(C)$ is an analytic subset of $\rho\Delta^n$ of codimension at least two for every $\rho$ with $\max(a,b)<\rho<1$.
We regard $C$ as an open subset of $\Delta^n$ with $\varpi=\mathrm{id}$.
Any intersection of analytic subsets is analytic, because the rings of germs of holomorphic functions are Noetherian.
Hence there is a smallest analytic subset $A$ of $\rho\Delta^n$ that contains $M$.
By \cref{lem:one-sheet}, it has codimension at least two.
We claim that $A=M$.

Otherwise, some irreducible component $W$ of $A$ contains a point of $C$.
If $W$ is a point, then this point does not belong to $M$, and we can remove it from $A$, which contradicts the choice of $A$.
Suppose that $\dim W\ge1$.
Then $W\cap C$ is a nonempty relatively open subset of $W$ and not discrete, so it contains a point at which some spray on $X$ dominates.
Let $\Sigma$ belong to this spray as in \cref{lem:data}, apply \cref{prop:along} to this spray and to $W$ with $J=A\cup(\Sigma\cap\rho\Delta^n)$, and let $c\in W\setminus W'$.
Let $\Omega'$ and $D$ be as in \cref{lem:sections} for $\zeta_0=(c,0)$.
By \cref{prop:along}\ref{it:along-dense}, there is a point $(w,t)\in\Omega'$ with $t\ne0$ and $w+t^ev_0\in\rho\Delta^n\setminus(A\cup\Sigma)$.
This point $w+t^ev_0$ belongs to $C\setminus\Sigma$, and $G(w,t,\cdot)$ is realized at it.
By \cref{lem:sections}, there is a section over $D$, so $c\in D\subset C$.
This shows that $W\cap M\subset W'$.
Hence we can replace the component $W$ of $A$ by the smaller analytic set $W'$ and still have an analytic set that contains $M$.
This contradicts the choice of $A$.
Hence $M=A$.
\end{proof}
\section{The envelope of holomorphy}\label{sec:envelopes}
We now prove \cref{thm:envelope} in the following stronger form, in which the spray may depend on the point and a discrete set of exceptional points is allowed.

\begin{theorem}\label{thm:exceptions}
Let $X$ be a Riemann domain over a Stein manifold $Y$, and let $j\colon X\to Z$ be the canonical map to its envelope of holomorphy.
Suppose that for every $x\in X$ some spray on $X$ dominates at $x$, or that $\dim Y\ge2$ and the set of points $x\in X$ at which no spray on $X$ dominates is discrete.
Then $j$ is an open embedding, $Z\setminus j(X)$ is an analytic subset of $Z$ of codimension at least two, and $X$ admits a complete K\"ahler metric.
\end{theorem}

If one spray on $X$ dominates at every point, then the first condition holds, so \cref{thm:exceptions} contains \cref{thm:envelope}.
We may assume that $Y$ is connected.
If $\dim Y=0$, then $X$ is a point.
If $\dim Y=1$, then $X$ is not compact, because a compact $X$ would have an open and compact image in $Y$.
Hence $X$ is a Stein manifold by the theorem of Behnke and Stein, and $j$ is biholomorphic.
The rest of this section is the proof of \cref{thm:exceptions} for $n=\dim Y\ge2$.
Then the set of points at which no spray dominates is discrete in both cases of the theorem.
Let $\pi\colon X\to Y$ be the projection.

The idea is to fill in the missing points over all coordinate domains in $Y$ and to show that the resulting space $Z$ is Stein and is the envelope of holomorphy of $X$.

\subsection{Filling in the missing points}\label{subsec:filling}
By a \emph{coordinate domain} we mean a connected open subset of $Y$ on which there are holomorphic coordinates.
Consider pairs $(O,C)$ of a coordinate domain $O$ and a connected component $C$ of $\pi^{-1}(O)$ such that $\pi$ maps $C$ biholomorphically onto $O\setminus A_C$, where $A_C$ is an analytic subset of $O$ of codimension at least two.
We call such a pair \emph{admissible}.
If $(O,C)$ is admissible and $O'\subset O$ is a coordinate domain, then $C\cap\pi^{-1}(O')$ is mapped onto the connected set $O'\setminus A_C$.
Hence it is a component of $\pi^{-1}(O')$, and $(O',C\cap\pi^{-1}(O'))$ is admissible.

Let $Z$ be the space obtained from the disjoint union of the sets $O$ over all admissible pairs $(O,C)$ as follows.
For admissible pairs $(O_1,C_1)$ and $(O_2,C_2)$, we identify a point $y\in O_1$ with the same point $y\in O_2$ if $C_1\cap\pi^{-1}(O')=C_2\cap\pi^{-1}(O')$ for some coordinate domain $O'\subset O_1\cap O_2$ that contains $y$.
This is an equivalence relation, as one sees by restriction to a ball around $y$ in the intersection of two such sets $O'$.
Let $\pi_Z\colon Z\to Y$ be the projection.
Each set $O$ is mapped injectively to $Z$, and these maps are charts for which $\pi_Z$ is locally biholomorphic.
The space $Z$ is Hausdorff.
Indeed, points over different points of $Y$ are separated by $\pi_Z$.
Two different points of $Z$ over $y$ are given by two pairs that we can restrict to a common ball $O'$ around $y$.
The restricted components are different and therefore disjoint, so the two charts over $O'$ are disjoint in $Z$.
Since $Y$ has a countable basis of coordinate balls $O$ and each $\pi^{-1}(O)$ has at most countably many components, $Z$ is second countable.

For every $x\in X$ there is a ball $O$ around $\pi(x)$ over which $\pi$ has a holomorphic section through $x$.
The image $C$ of this section is a component of $\pi^{-1}(O)$, and $(O,C)$ is admissible with $A_C=\varnothing$.
Let $j(x)\in Z$ be the point given by $\pi(x)\in O$.
It does not depend on $O$, because over a smaller ball the component through $x$ is the same.
This defines a locally biholomorphic map $j\colon X\to Z$ with $\pi_Z\circ j=\pi$.
If $j(x)=j(x')$, then $x$ and $x'$ lie over the same point in one component on which $\pi$ is injective, so $x=x'$.
Hence $j$ is an open embedding.
In the chart $O$ of an admissible pair $(O,C)$, the image $j(X)$ is $O\setminus A_C$.
Therefore, $Z\setminus j(X)$ is an analytic subset of $Z$ of codimension at least two, and $Z$ is connected.
Thus $Z$ is a Riemann domain over $Y$.
So far, we have not used the sprays.

\subsection{Extension of Hartogs figures}\label{subsec:steinness}
Let $\Phi\colon\Delta^n\to Y$ be a biholomorphic map onto an open set, let $\cH\subset\Delta^n$ be a Hartogs figure, and let $\zeta\colon\cH\to Z$ be a holomorphic map with $\pi_Z\circ\zeta=\Phi|_\cH$.
We claim that $\zeta$ extends to a holomorphic map $\Delta^n\to Z$ with this property.

The map $\zeta$ is locally biholomorphic, so $F=\zeta^{-1}(Z\setminus j(X))$ is an analytic subset of $\cH$ of codimension at least two.
The map $\gamma=j^{-1}\circ\zeta$ on $\cH\setminus F$ satisfies $\pi\circ\gamma=\Phi$.
By \cref{prop:lifted-figure}, the component $C$ of $\pi^{-1}(\Phi(\Delta^n))$ that contains the image of $\gamma$ forms an admissible pair with $\Phi(\Delta^n)$.
The chart of this pair gives a lift $\Delta^n\to Z$ of $\Phi$.
It agrees with $\zeta$ on $\cH\setminus F$, and hence on $\cH$.

\subsection{The enlarged domain is Stein}\label{subsec:stein}
We use the criterion of Docquier and Grauert \cite[Definitions~14--16 and Satz~10]{DG60}.
They add to the Riemann domain $Z$ over the Stein manifold $Y$ its ideal boundary and obtain a Hausdorff space $Z^*\supset Z$ to which $\pi_Z$ extends continuously.
According to the criterion, $Z$ is Stein if there is no continuous map $\varphi\colon\overline\Delta^n\to Z^*$ with the following properties: $\varphi(\Delta^n)\subset Z$, some point of $\overline\Delta^n$ is mapped to the ideal boundary, the image of $\{\lvert z\rvert=1,\ \lVert w\rVert<1\}$ is relatively compact in $Z$, and $\pi_Z\circ\varphi$ extends to a biholomorphic map $\Psi$ from a neighborhood of $\overline\Delta^n$ onto an open subset of $Y$.

Suppose that there is such a map $\varphi$.
By continuity, the image of $\{\lvert z\rvert=1,\ \lVert w\rVert\le1\}$ is contained in a compact subset of $Z$.
Hence $\varphi(L)\subset Z$ for the compact set
\[
L=\{\lvert z\rvert=1,\ \lVert w\rVert\le1\}\cup\{\lvert z\rvert\le1,\ w=0\}.
\]
The projection $\pi_Z$ is injective on the compact set $\varphi(L)$, because $\Psi$ is injective, and it is locally injective.
Therefore, it is injective on a neighborhood $N$ of $\varphi(L)$ in $Z$, and $(\pi_Z|_N)^{-1}\circ\Psi$ is a lift of $\Psi$ to $Z$ on a neighborhood of $L$ that agrees with $\varphi$ on $L$.
If $r>1$ and $a<1$ are close to $1$ and $b>0$ is small, then this neighborhood contains $r\cH$, where $\cH$ is the figure with the parameters $a,b$, and $\Psi$ is biholomorphic near $r\overline\Delta^n$.
By \cref{subsec:steinness}, applied to $\Phi(\cdot)=\Psi(r\,\cdot)$, there is a lift $\widetilde\Psi\colon r\Delta^n\to Z$ of $\Psi$ that agrees with $\varphi$ at $0$.
Two lifts of the same map that agree at one point agree on connected sets, so $\widetilde\Psi=\varphi$ on $\Delta^n$, and by continuity on $\overline\Delta^n$.
This is a contradiction, since $\widetilde\Psi(\overline\Delta^n)\subset Z$.
Hence $Z$ is Stein.

\subsection{End of the proof}\label{subsec:end-envelope}
Since $Z\setminus j(X)$ has codimension at least two, every holomorphic function on $X$ extends to $Z$.
We show that $Z$ is the envelope of holomorphy of $X$.
Let $j'\colon X\to X'$ be a holomorphic map over $Y$ to a Riemann domain $X'$ over $Y$ such that every holomorphic function on $X$ extends to $X'$.
Choose a proper holomorphic embedding $\iota\colon Z\to\C^m$.
The components of $\iota\circ j$ extend to $X'$ and give a holomorphic map $\iota'\colon X'\to\C^m$.
The analytic set $\iota'^{-1}(\iota(Z))$ contains the nonempty open set $j'(X)$, so it is all of $X'$.
Hence $\iota^{-1}\circ\iota'$ is a holomorphic map $X'\to Z$ over $Y$ that is compatible with $j$ and $j'$, and it is the only one.
Thus $Z$ has the universal property of the envelope of holomorphy.

Finally, the complement of an analytic subset in a Stein manifold admits a complete K\"ahler metric \cite[Satz~A]{Gra56}.
This proves \cref{thm:exceptions}, and hence \cref{thm:envelope}.
\qed
\section{Finite families of sprays}\label{sec:families}
If only finitely many sprays together dominate, then no single one of them needs to reach a ball around a point, and the argument of \cref{sec:lifted} does not apply.
In this section, we prove a weaker statement for such families, \cref{prop:propagation}.

\subsection{The setting}\label{subsec:family-setting}
Let $X$ be an open subset of a complex manifold $Y$ of dimension $n\ge2$, and let $s_1,\dots,s_k$ be sprays on $X$ that dominate jointly at every point.
Let $\Phi\colon\Delta^n\to Y$ be a biholomorphic map onto an open set, let $\cH\subset\Delta^n$ be a Hartogs figure, and suppose that $\cH\setminus\Phi^{-1}(X)$ is countably thin of order two in $\cH$.
We identify $\Delta^n$ with its image and set $F=\cH\setminus X$.
Then we are in the setting of \cref{subsec:setting}, where the Riemann domain is the component of $X$ that contains $\cH\setminus F$, the map $\gamma$ is the inclusion, $C$ is the component of $X\cap\Delta^n$ that contains $\cH\setminus F$, and $\varpi$ is the inclusion $C\to\Delta^n$.
Let $\max(a,b)<\rho<1$, and let $f$ and $\Sigma$ be as in \cref{lem:data}.
We write
\[
M=\rho\Delta^n\setminus C .
\]
Let $\Gamma_1,\dots,\Gamma_k$ be maps $G_i(x,\cdot)$ as in \cref{lem:off-poles} or $G_i(w,t,\cdot)$ with $t\ne0$ as in \cref{prop:along}, and let $x=\Gamma_i(0)\in\rho\Delta^n$ be their common center.
If $x\in C\setminus\Sigma$, then these maps are realized at $x$, so all their values lie in $C$ by \eqref{eq:stays}.
In other words,
\begin{equation}\label{eq:observation}
\text{if some value of some }\Gamma_i\text{ lies in }M,\text{ then }x\in M\cup\Sigma .
\end{equation}
The set $M\cup(\Sigma\cap\rho\Delta^n)$ is closed in $\rho\Delta^n$, and $\Sigma$ is an analytic subset of the open set $C$.
Thus $M\cup\Sigma$ is countably thin of order one near every point near which $M$ is.

\subsection{Codimension one}\label{subsec:codim-one}
As a first step, we show that the missing set is small in a weak sense.

\begin{lemma}\label{lem:codim-one}
The set $M$ is countably thin of order one in $\rho\Delta^n$, and $M=\rho\Delta^n\setminus X$.
\end{lemma}

\begin{proof}
Let $\rho\Delta^n_f=\rho\Delta^n\setminus\{f=0\}$, and let $O$ be the set of all points of $\rho\Delta^n_f$ near which $M$ is countably thin of order one.
This set is open, and it is not empty, since it contains $C\cap\rho\Delta^n_f$.
Let $c\in\rho\Delta^n_f$ be a point of the closure of $O$, and let $G_1,\dots,G_k$ be the maps of \cref{lem:off-poles} at $c$.
For fixed $v$ close to $0$, the map $\vartheta_{i,v}=G_i(\cdot,v)$ is biholomorphic near $c$, since it is the identity for $v=0$.
If $\vartheta_{i,v}(x)\in M$, then $x\in M\cup\Sigma$ by \eqref{eq:observation}.
Hence, if $M$ is countably thin of order one near $x$, then so it is near $\vartheta_{i,v}(x)$.
The map
\[
(v_1,\dots,v_k)\longmapsto\vartheta_{k,v_k}\circ\dots\circ\vartheta_{1,v_1}(c)
\]
has a surjective differential at $0$ by \cref{lem:off-poles}.
By the implicit function theorem, for every $x$ close to $c$ there are small vectors $v_i$ with $\vartheta_{k,v_k}\circ\dots\circ\vartheta_{1,v_1}(x)=c$.
Choosing $x\in O$, we obtain $c\in O$.
Since $\rho\Delta^n_f$ is connected, it is equal to $O$.
Together with the hypersurface $\{f=0\}$, this shows that $M$ is countably thin of order one in $\rho\Delta^n$.

In particular, $C$ is dense in $\rho\Delta^n$.
Since $C$ is a component of $X\cap\Delta^n$, there is no other component that meets $\rho\Delta^n$, so $M=\rho\Delta^n\setminus X$.
\end{proof}

\subsection{Moving off a hypersurface}\label{subsec:moving}
To pass to codimension two, we study $M$ on hypersurfaces.
We use the following elementary fact.

\begin{lemma}\label{lem:slicing}
Let $O$ be a complex manifold, let $T\subset\C$ be a nonempty open set, and let $S\subset O$ be a closed set such that $S\times T$ is countably thin of order one in $O\times T$.
Then $S$ is countably thin of order one in $O$.
\end{lemma}

\begin{proof}
There are countably many products $O_l\times T_l$ of connected open sets $O_l\subset O$ and $T_l\subset T$ and holomorphic functions $f_l\not\equiv0$ on them such that $S\times T$ is contained in the union of the sets $\{f_l=0\}$.
For each $l$, the set of all $t\in T_l$ with $f_l(\cdot,t)\equiv0$ is discrete in $T_l$.
Hence there is a point $t\in T$ that lies in none of these countably many sets.
Then $S$ is contained in the union of the zero sets of the functions $f_l(\cdot,t)$ over all $l$ with $t\in T_l$.
\end{proof}

\begin{lemma}\label{lem:moving}
Let $W$ be a complex submanifold of dimension $n-1$ of an open subset of $\rho\Delta^n$, let $c\in W$, let $v_0\in\C^n$ be a vector that is not tangent to $W$ at $c$, and let $e\ge1$.
Let $G_1,\dots,G_k$ be holomorphic maps from a neighborhood of $(c,0,0)$ in $W\times\C\times\C^d$ to $\Delta^n$ with $G_i(w,t,0)=w+t^ev_0$ such that the images of $\partial_uG_i(c,0,0)$ together span $\C^n$.
Suppose that for $t\ne0$ the maps $G_i(w,t,\cdot)$ are realized at $w+t^ev_0$ if this point lies in $C\setminus\Sigma$.
Then there is a holomorphic map $\kappa$ from a neighborhood of $(c,0)$ in $W\times\C$ to $\rho\Delta^n$ with the following properties for $t\ne0$: the map $\kappa$ is locally biholomorphic at $(y,t)$, the point $\kappa(y,t)$ does not lie in $W$, and if $y\in M$, then $\kappa(y,t)\in M\cup\Sigma$.
Moreover, $M\cap W$ is countably thin of order one in a neighborhood of $c$ in $W$.
\end{lemma}

\begin{proof}
Choose $i$ and $u_0\in\C^d$ such that $\partial_uG_i(c,0,0)u_0$ is not tangent to $W$ at $c$.
Consider the equation
\[
G_i(w,t,\beta u_0)=y,\qquad y\in W,
\]
for $(w,\beta)\in W\times\C$ near $(c,0)$.
Since $G_i(w,0,0)=w$, its derivative with respect to $(w,\beta)$ at $(c,0,0)$ is invertible by the choice of $u_0$.
Hence there is a holomorphic solution $w=w(y,t)$, $\beta=\beta(y,t)$ near $(c,0)$ with $w(y,0)=y$ and $\beta(y,0)=0$.
Set $\kappa(y,t)=w(y,t)+t^ev_0$.
The map $(y,t)\mapsto(w(y,t),t)$ is biholomorphic near $(c,0)$, and since $v_0$ is not tangent to $W$ at $c$, the map $(w,t)\mapsto w+t^ev_0$ is locally biholomorphic for $t\ne0$ close to $0$ and its values do not lie in $W$ there.
If $y\in M$, then $y$ is a value of $G_i(w(y,t),t,\cdot)$, so $\kappa(y,t)\in M\cup\Sigma$ as in \eqref{eq:observation}.

By \cref{lem:codim-one}, $M$ is countably thin of order one.
Hence so is $M\cup\Sigma$, and so is its preimage under $\kappa$ in $O\times T$, where $O$ is a neighborhood of $c$ in $W$ and $T$ is a small punctured disc around $0$.
This preimage contains $(M\cap O)\times T$, and \cref{lem:slicing} gives the last statement.
\end{proof}

\subsection{Codimension two}\label{subsec:codim-two}
We can now prove the main result of this section.

\begin{proposition}\label{prop:propagation}
Let $X$ be an open subset of a complex manifold $Y$ of dimension $n\ge2$ on which finitely many sprays dominate jointly at every point.
Let $\Phi\colon\Delta^n\to Y$ be a biholomorphic map onto an open set, let $\cH\subset\Delta^n$ be a Hartogs figure, and suppose that $\cH\setminus\Phi^{-1}(X)$ is countably thin of order two in $\cH$.
Then $\Delta^n\setminus\Phi^{-1}(X)$ is countably thin of order two in $\Delta^n$.
If $n=2$, then it is discrete.
\end{proposition}

\begin{proof}
We use the notation of \cref{subsec:family-setting}.
By \cref{lem:codim-one}, $M$ is contained in $\{f=0\}$ and countably many hypersurfaces $W$ of open subsets of $\rho\Delta^n_f$.
Here we have enlarged the analytic sets that cover $M$ locally to hypersurfaces.
The singular points of these hypersurfaces form analytic sets of codimension at least two.
Let $c$ be a smooth point of one of the hypersurfaces $W$ with $f(c)\ne0$, and let $v_0$ be a vector that is not tangent to $W$ at $c$.
With the maps $G_i(x,v)$ of \cref{lem:off-poles}, the maps $G_i(w+tv_0,v)$ satisfy the assumptions of \cref{lem:moving} with $e=1$ and $d=r$.
Hence $M\cap W$ is countably thin of order one in $W$ near $c$, and therefore countably thin of order two in $\rho\Delta^n$ near $c$.

Now let $W$ be an irreducible component of $\{f=0\}\cap\rho\Delta^n$.
By \cref{lem:hypersurfaces-meet}, it meets $\cH$, and since $F$ contains no nonempty relatively open subset of $W$, it contains a point of $C$.
The sprays dominate jointly at this point.
Let $W'$ be as in \cref{prop:along} with $J=\varnothing$.
For every $c\in W\setminus W'$, \cref{lem:moving} applies to the maps of \cref{prop:along}.
Hence $M\cap W$ is contained in the union of $W'$ and a countable union of analytic sets of codimension at least two in open subsets of $\rho\Delta^n$.
Since $\rho\Delta^n$ is second countable, countably many of the neighborhoods of points $c$ obtained in this way suffice.
The set $W'$ also has codimension at least two, so $M$ is countably thin of order two in $\rho\Delta^n$.
As $\rho$ was arbitrary, $\Delta^n\setminus X$ is countably thin of order two in $\Delta^n$.

\emph{Dimension two.}
Let $n=2$.
Then $M$ is a countable closed subset of $\rho\Delta^2$, and we have to show that it is discrete.
Let $\Sigma_1$ be the union of the one-dimensional irreducible components of $\Sigma\cap\rho\Delta^2$.
The remaining points of $\Sigma\cap\rho\Delta^2$ form a countable set.
By \cref{fact:removal}\ref{it:rem-sets}, the closure of $\Sigma_1$ in $\rho\Delta^2$ is a hypersurface.
Let $A$ be the union of this closure and $\{f=0\}\cap\rho\Delta^2$.
Then $(M\cup\Sigma)\cap(\rho\Delta^2\setminus A)$ is countable.

We have $M\subset A$.
Indeed, let $q\in M\setminus A$, and let $G_i$ be the maps of \cref{lem:off-poles} at $q$.
Choose $i$ and $v_0$ with $\partial_vG_i(q,0)v_0\ne0$.
The equation $G_i(x(\tau),\tau v_0)=q$ with $x(0)=q$ has a holomorphic solution $x(\tau)$ near $\tau=0$, and $x'(0)=-\partial_vG_i(q,0)v_0\ne0$.
By \eqref{eq:observation}, all points $x(\tau)$ lie in $M\cup\Sigma$, but only countably many of them can lie in this set, which is a contradiction.

Let $W$ be an irreducible component of $A$.
It contains a point of $C$, either because it is a component of the closure of $\Sigma_1\subset C$ or, as before, because it is a component of $\{f=0\}\cap\rho\Delta^2$.
Let $W'$ be as in \cref{prop:along} with $J=\varnothing$, and enlarge it by the intersections of $W$ with the other irreducible components of $A$.
The enlarged set $W'$ is still a discrete subset of $W$.
Let $q\in W\setminus W'$, and let $\kappa$ be the map of \cref{lem:moving} for $c=q$.
The points $\kappa(q,t)$ with $t\ne0$ close to $0$ do not lie in $W$, so they do not lie in $A$.
They form an uncountable set, since $\kappa(q,0)=q\in W$ and $\kappa(q,\cdot)$ is holomorphic and not constant.
If $q\in M$, then all of them lie in $M\cup\Sigma$, which is a contradiction.
Hence $M\cap W\subset W'$.
Since the components $W$ are locally finite in $\rho\Delta^2$, the closed set $M$ is discrete in $\rho\Delta^2$.
\end{proof}
\section{Compact sets}\label{sec:holes}
In this section, we prove \cref{thm:compact}.
Let $Y$ be a Stein manifold of dimension $n\ge2$, let $K\subset Y$ be compact, and suppose that finitely many sprays $s_i\colon E_i\to X$, $1\le i\le k$, dominate jointly at every point of $X=Y\setminus K$.
We may assume that $Y$ is connected.
For local coordinates $y$ of $Y$, $\lVert y\rVert$ denotes the Euclidean norm.

\subsection{Hartogs figures at a maximum}\label{subsec:maximum}
Compactness is used in the following form.
Since $Y$ is Stein, there is a smooth strictly plurisubharmonic function $\psi$ on $Y$, which we fix.
Its restriction to a nonempty compact set has a maximum, and near such a point the set lies on one side of a hypersurface.

\begin{lemma}\label{lem:maximum}
Let $K_0\subset Y$ be a nonempty compact set.
There are a point $q\in K_0$, holomorphic coordinates $y=(y_1,\dots,y_n)$ of $Y$ near $q$ with $y(q)=0$, and a constant $\varepsilon>0$ such that $\operatorname{Re}y_n+\varepsilon\lVert y\rVert^2\le0$ on $K_0$ near $q$.
\end{lemma}

\begin{proof}
Let $q$ be a point at which $\psi|_{K_0}$ attains its maximum.
In local coordinates $y$ with $y(q)=0$, Taylor's formula gives a holomorphic polynomial $h$ of degree at most two with $h(0)=0$ and a constant $\varepsilon>0$ such that
\[
\psi(y)-\psi(q)\ge\operatorname{Re}h(y)+2\varepsilon\lVert y\rVert^2
\]
near $0$, and the left side is at most $0$ on $K_0$.
If $dh(0)\ne0$, we take $h$ as the last coordinate and decrease $\varepsilon$.

If $dh(0)=0$, then $h$ is homogeneous of degree two.
Let $g(y)=\operatorname{Re}h(y)+\varepsilon\lVert y\rVert^2$.
This is a real quadratic form with $g(y)\le-\varepsilon\lVert y\rVert^2$ on $K_0$ near $0$.
Since $g(v)+g(\mathrm iv)=2\varepsilon\lVert v\rVert^2$, there is a vector $v$ with $g(v)>0$.
For small $\tau>0$, consider the function $y\mapsto g(y-\tau v)$ on the intersection of $K_0$ with a fixed small closed ball around $0$.
Its value at $0$ is $\tau^2g(v)>0$, and it is negative on the boundary sphere.
Hence it has a positive maximum at an interior point $q'\in K_0$.
Since $g$ is a quadratic form and $g(q'-\tau v)\ne0$, the differential of this function at $q'$ is not zero.
The function is strictly plurisubharmonic, and the first case applies to it and the point $q'$, because it only uses a local maximum.
\end{proof}

\subsection{Reduction to small sets}\label{subsec:small}
We show that $K$ is countably thin of order two in $Y$.
Let $K_0$ be the set of all points of $K$ near which $K$ is not countably thin of order two.
It is compact.
Suppose that it is not empty, and let $q$, $y$ and $\varepsilon$ be as in \cref{lem:maximum}.
For small $\mu,\nu>0$, let $\Phi\colon\Delta^n\to Y$ be the map that is given in the coordinates $y$ by
\[
\Phi(z,w)=\bigl(\mu z,\ \mu w_2,\ \dots,\ \mu w_{n-1},\ \nu(w_1+\tfrac12)\bigr),
\]
and let $\cH$ be the Hartogs figure with the parameters $a=\frac12$ and $b=\frac14$.
If $\nu$ is small compared with $\mu^2$, then $\Phi(\cH)$ does not meet $K_0$.
Indeed, for $\lvert z\rvert>\frac12$ we have $\varepsilon\lVert y\rVert^2\ge\varepsilon\mu^2/4$ and $\operatorname{Re}y_n\ge-\nu/2$, and for $\max_i\lvert w_i\rvert<\frac14$ we have $\operatorname{Re}y_n>0$.
On the other hand, $q=\Phi(0,(-\frac12,0,\dots,0))$ lies in $\Phi(\Delta^n)$.

Since $\Phi(\cH)$ does not meet $K_0$, the set $\cH\setminus\Phi^{-1}(X)$ is countably thin of order two in $\cH$.
By \cref{prop:propagation}, $\Delta^n\setminus\Phi^{-1}(X)$ is countably thin of order two in $\Delta^n$.
This contradicts $q\in K_0$.

If $n=2$, we can now apply \cref{prop:propagation} to a small bidisc around any point of $K$ and to any Hartogs figure in it.
It follows that $K$ is discrete, and since $K$ is compact, it is finite.
This proves \cref{thm:compact} for $n=2$.

\subsection{Extension of bundles}\label{subsec:bundles}
Let $n\ge3$.
We extend the bundles $E_i$ over $K$ as sheaves.
A coherent sheaf is called reflexive if it is isomorphic to its double dual.
Locally, a reflexive sheaf is the kernel of a homomorphism between free sheaves of finite rank.
Hence, by \cref{fact:removal}\ref{it:rem-functions},
\begin{equation}\label{eq:reflexive}
\text{sections of a reflexive sheaf extend uniquely over countably thin sets of order two.}
\end{equation}

\begin{lemma}\label{lem:shell}
Let $0<a<\rho<1$, let $A$ be countably thin of order two in $\Delta^n$, and let $V$ be a holomorphic vector bundle on $\Delta^n\setminus A$.
Let $\cS$ be the set of all $(z,w)\in\Delta^n$ with $\lvert z\rvert>a$ or $\lvert w_1\rvert>a$.
Then for every holomorphic section of $V$ over $\cS\setminus A$ there is a holomorphic section over $\rho\Delta^n\setminus A$ that agrees with it on $(\cS\cap\rho\Delta^n)\setminus A$.
\end{lemma}

\begin{proof}
We extend the section along discs that do not meet $A$.
Choose $\rho<\rho'<1$ and $\varepsilon>0$ with $\rho'+\varepsilon<1$, $\rho+\varepsilon<\rho'$ and $a+\varepsilon<\rho'$.
For $\beta\in\rho'\Delta^{n-1}$ and $\xi\in\varepsilon\Delta^{n-1}$, let
\[
D_{\beta,\xi}=\{(z,\beta+z\xi):\lvert z\rvert\le\rho\}\subset\Delta^n .
\]
We call $(\beta,\xi)$ good if $D_{\beta,\xi}$ does not meet $A$.
The good pairs form an open set.
The other pairs lie in the image of $A\times\varepsilon\Delta^{n-1}$ under the map $((z,w),\xi)\mapsto(w-z\xi,\xi)$.
Since $A$ is contained in a countable union of real submanifolds of dimension at most $2n-4$, this image is a countable union of smooth images of manifolds of real codimension at least two in the parameter space.
As in the proof of \cite[Lemma~3.4(b)]{AdR}, the set of good pairs is therefore connected and dense.

Let $(\beta_0,\xi_0)$ be good.
The discs $D_{\beta,\xi}$ with $(\beta,\xi)$ in a small polydisc $\Pi$ around $(\beta_0,\xi_0)$ are parametrized by the product of a disc and $\Pi$, also for slightly larger discs.
The pullback of $V$ to this product is trivial, because the product is a contractible Stein manifold.
The given section is defined for $\lvert z\rvert>a$.
It extends to the discs $D_{\beta,\xi}$ with $(\beta,\xi)\in\Pi$ if and only if its Laurent coefficients of negative order in $z$ vanish.
These are holomorphic functions on $\Pi$, so they vanish on $\Pi$ if they vanish on a nonempty open subset.
Hence the set of good pairs near which the section extends along the discs is open and closed in the set of good pairs.
It is not empty, because for $\lvert\beta_1\rvert>a+\varepsilon$ the disc $D_{\beta,\xi}$ is contained in $\cS$.
Therefore, the section extends along $D_{\beta,\xi}$ for every good pair.

For fixed $\xi$, the extensions define a section over the open set $O_\xi$ of all $(z,w)\in\rho\Delta^n$ for which $(w-z\xi,\xi)$ is good.
We show that every point $(z,w)\in\rho\Delta^n\setminus A$ lies in some $O_\xi$.
We have $w-z\xi\in\rho'\Delta^{n-1}$ for all $\xi\in\varepsilon\Delta^{n-1}$.
If $(w-z\xi,\xi)$ is not good, then there is a point $(z',w')\in A$ with $w'-w=(z'-z)\xi$.
Then $z'\ne z$, and $\xi=(w'-w)/(z'-z)$ lies in a countable union of smooth images of manifolds of dimension at most $2n-4$, which has measure zero in $\C^{n-1}$.

It remains to compare the sections for two values $\xi$ and $\xi'$.
The complement of $O_\xi$ in $\rho\Delta^n$ is contained in the set of all $(z,w)$ such that $w-z\xi=w'-z'\xi$ for some $(z',w')\in A$.
This is a countable union of smooth images of manifolds of dimension at most $2n-2$.
Hence $O_\xi\cap O_{\xi'}$ is connected and dense in $\rho\Delta^n$, again by the proof of \cite[Lemma~3.4(b)]{AdR}.
The two sections agree for $\lvert z\rvert>a$, so they agree on $O_\xi\cap O_{\xi'}$.
Thus they define a section over $\rho\Delta^n\setminus A$, and by the identity theorem it agrees with the given one on the connected set $(\cS\cap\rho\Delta^n)\setminus A$.
\end{proof}

\begin{lemma}\label{lem:reflexive}
Let $n\ge3$, and suppose that $K$ is countably thin of order two in $Y$, as shown in \cref{subsec:small}.
Let $V$ be a holomorphic vector bundle on $X=Y\setminus K$, and let $\iota\colon X\to Y$ be the inclusion.
Then the direct image under $\iota$ of the sheaf of sections of $V$ is a coherent reflexive sheaf on $Y$.
\end{lemma}

\begin{proof}
Let $\mathcal V$ be this direct image.
Let $K_0$ be the set of all points of $Y$ that have no neighborhood on which $\mathcal V$ is coherent and reflexive.
It is a closed subset of $K$.
Suppose that it is not empty, and let $q$, $y$ and $\varepsilon$ be as in \cref{lem:maximum}.
For small $\mu,\nu>0$, consider the polydisc around $q$ with the coordinates $(z,w)\in\Delta^n$ given by
\[
y=(\mu z,\ \mu w_1,\ \dots,\ \mu w_{n-2},\ \nu w_{n-1}).
\]
Here $w_1$ and $w_{n-1}$ are different variables, since $n\ge3$.
Let $a=\frac12$, and let $\cS$ be as in \cref{lem:shell}.
If $\nu$ is small compared with $\mu^2$, then neither $\cS$ nor the set $\{\operatorname{Re}w_{n-1}>0\}$ meets $K_0$.
Indeed, on $\cS$ we have $\varepsilon\lVert y\rVert^2\ge\varepsilon\mu^2/4$ and $\operatorname{Re}y_n>-\nu$.

Thus $\mathcal V$ is coherent and reflexive on the union of $\cS$ and $\{\operatorname{Re}w_{n-1}>0\}$.
To apply the extension theorem of Siu, we consider $(z,w_1)$ as the fiber variables and $(w_2,\dots,w_{n-1})\in\Delta^{n-2}$ as the parameters.
By \eqref{eq:reflexive}, sections of $\mathcal V$ extend over analytic sets of dimension at most $n-2$.
Hence \cite[Theorem~1]{Siu71} applies and gives a coherent sheaf on $\Delta^n$ that agrees with $\mathcal V$ on this union.
Let $\mathcal G$ be its double dual, which is reflexive and also agrees with $\mathcal V$ there.

Let $A\subset\Delta^n$ be the union of $K\cap\Delta^n$ and the set of points at which $\mathcal G$ is not locally free.
The latter is an analytic set of codimension at least two, since $\mathcal G$ is reflexive.
Hence $A$ is countably thin of order two.
On $\Delta^n\setminus A$, both $\mathcal V$ and $\mathcal G$ are given by vector bundles.
Let $\frac12<\rho<1$.
By \cref{lem:shell}, applied to the bundles of homomorphisms between them, the isomorphism between $\mathcal V$ and $\mathcal G$ over $\cS\setminus A$ and its inverse extend to $\rho\Delta^n\setminus A$.
They are inverse to each other there by the identity theorem.
By \eqref{eq:reflexive} for $\mathcal G$ and for the bundle $V$, the sections of both sheaves over an open subset of $\rho\Delta^n$ are the sections over the complement of $A$.
Hence $\mathcal V$ is isomorphic to $\mathcal G$ on $\rho\Delta^n$, so it is coherent and reflexive near $q$.
This contradicts $q\in K_0$.
\end{proof}

\subsection{End of the proof}\label{subsec:end-compact}
Let $n\ge3$, and let $\mathcal E_i$ be the direct image of the sheaf of sections of $E_i$ as in \cref{lem:reflexive}.
The differentials of the sprays along the fibers at the zero vectors give homomorphisms from the sheaves of sections of $E_i$ to the tangent sheaf of $X$.
By \eqref{eq:reflexive}, applied to the tangent sheaf of $Y$, they extend to a homomorphism
\[
\sigma\colon\mathcal E_1\oplus\dots\oplus\mathcal E_k\to\mathcal T_Y .
\]
Let $A$ be the set of all points of $Y$ at which $\sigma$ is not surjective.
It is an analytic subset of $Y$, because the cokernel of $\sigma$ is coherent.
Since the sprays dominate jointly at every point of $X$, we have $A\subset K$.
We show that $A=K$.

Let $q\in K$, and suppose that $\sigma$ is surjective at $q$.
In a coordinate neighborhood $O$ of $q$, which we regard as an open subset of $\C^n$, let $e_{i,1},\dots,e_{i,r_i}$ be sections that generate $\mathcal E_i$.
For $x\in O\setminus K$ and small $u\in\C^{r_i}$, set
\[
G_i(x,u)=s_i\Bigl(\sum_lu_le_{i,l}(x)\Bigr).
\]
The Taylor coefficients of $G_i$ in $u$ are holomorphic on $O\setminus K$, and by Cauchy's estimates those of degree $m\ge1$ are bounded by $\Lambda^m$ near every point of $O\setminus K$, with a constant $\Lambda$ that depends on the point.
By \cref{fact:removal}\ref{it:rem-functions}, they extend to $O$ and have such bounds near every point of $O$.
Hence $G_i$ extends to a holomorphic map from a neighborhood of $(q,0)$ in $O\times\C^{r_i}$ to $O$ with $G_i(x,0)=x$.
Since $s_i$ is defined on all of $E_i$ and has values in $X$, the identity theorem shows that $G_i(x,u)\in X$ for all $x\in O\setminus K$ near $q$ and all $u$ in a ball around $0$ that does not depend on $x$.

For small $u$, let $\Theta_{i,u}$ be the inverse of the map $G_i(\cdot,u)$ near $q$.
If $y\in K$ is close to $q$, then $\Theta_{i,u}(y)\in K$, since otherwise $y$ would be a point of $X$.
The derivative of $\Theta_{i,u}(q)$ in $u$ at $u=0$ is $-\partial_uG_i(q,0)$, and its image is spanned by the values at $q$ of the vector fields $\sigma(e_{i,1}),\dots,\sigma(e_{i,r_i})$.
Since $\sigma$ is surjective at $q$, the map
\[
(u_1,\dots,u_k)\longmapsto\Theta_{k,u_k}\circ\dots\circ\Theta_{1,u_1}(q)
\]
has a surjective differential at $0$, so its image contains a neighborhood of $q$.
But all its values lie in $K$, and $K$ has no interior points.
This contradiction shows that $A=K$.

Thus $K$ is a compact analytic subset of the Stein manifold $Y$, and therefore it is finite.
This proves \cref{thm:compact}.
\qed
\section{Questions}\label{sec:questions}
By \cref{thm:envelope}, elliptic domains in Stein manifolds admit complete K\"ahler metrics.
The same holds for every subelliptic domain $X$ in a Stein manifold $Y$ of dimension two.
Indeed, let $Z$ be the union of $X$ and the isolated points of $Y\setminus X$, which is an open subset of $Y$.
If $\Phi\colon\Delta^2\to Y$ is a biholomorphic map onto an open set that maps a Hartogs figure $\cH$ into $Z$, then $\cH\setminus\Phi^{-1}(X)$ is discrete, so $\Phi$ maps $\Delta^2$ into $Z$ by \cref{prop:propagation}.
Hence $Z$ is Stein by the argument of \cref{subsec:stein}, and $X$ is the complement of a discrete set in $Z$, so it admits a complete K\"ahler metric \cite[Satz~A]{Gra56}.
In higher dimensions, the complement of a subelliptic domain in its envelope need not be analytic (\cref{subsec:results}), and we do not know the answer to the following question.
\begin{question}\label{q:metric}
Does every subelliptic open subset of a Stein manifold of dimension at least three admit a complete K\"ahler metric?
\end{question}
The proof that the domain in \cref{thm:envelope} has only one sheet over its envelope uses balls that are reached by a single spray, and finitely many sprays need not provide such balls.
\begin{question}\label{q:riemann}
Is the canonical map to the envelope of holomorphy injective for every subelliptic Riemann domain over a Stein manifold?
\end{question}

\end{document}